\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,alltt}
\usepackage[expansion=false]{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\pdftrailerid{}
\hypersetup{pdfauthor={Peter Graham},
  pdftitle={Proof of Kurokawa's conjecture on singular motions of control moment gyros}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\title{Proof of Kurokawa's conjecture on singular motions of control moment gyros}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{December 31, 2026}

\begin{document}
\maketitle

\begin{abstract}
Single-gimbal control moment gyros steer a satellite by tilting spinning
wheels, here all of the same constant angular momentum, about fixed axes
perpendicular to their spin. An array of such gyros is singular when the
torques it can produce do not span space. We prove Kurokawa's conjecture that
an array of more than three gyros, any three with linearly independent axes,
cannot move continuously through singular settings while its total angular
momentum stays constant. More generally, each total momentum has only finitely
many singular settings as soon as no two axes are parallel, which Wu, Wu and
Chou proved for arrays mounted symmetrically in a pyramid. The proof passes to
complex momenta and shows that the equations for singular settings have no
solutions at infinity, and both statements are checked in Lean.

This work has not yet been reviewed by experts. The proof, the Lean
formalization and the text were produced by AI models from OpenAI,
Anthropic and Google, working under the author's direction.
\end{abstract}

\section{Introduction}

An array of $n$ single-gimbal control moment gyros has fixed unit axes
$g_1,\dots,g_n\in\R^3$. Its wheels have equal, nonzero and constant angular
momentum, which we normalize to one. The momentum of wheel $i$ is then a unit
vector $h_i$ perpendicular to $g_i$, and turning the gimbal rotates $h_i$ about
$g_i$. The total momentum is $H=h_1+\dots+h_n$. As gimbal $i$ turns, $h_i$
moves in the direction $g_i\times h_i$, the direction of the torque. The
setting $(h_1,\dots,h_n)$ is \emph{singular} if the vectors $g_i\times h_i$ do
not span $\R^3$.

A standard way out of a singular setting is a null motion, which turns the
gimbals without changing $H$. It fails if the array stays singular all the way
along, which Yoon \cite{yoon} calls degenerate null motion. We show that this
cannot happen when no two axes are parallel. For such an array, every null
motion that turns a gimbal passes through settings that are not singular.

\begin{theorem}\label{thm:main}
Let $g_1,\dots,g_n\in\R^3$ be unit vectors, no two of them parallel
($g_i\ne\pm g_j$ for $i\ne j$), and let $H\in\R^3$. There are only finitely many $n$-tuples of unit vectors
$h_i\in\R^3$ with $g_i\cdot h_i=0$ and $\sum_i h_i=H$ for which the vectors
$g_i\times h_i$ do not span $\R^3$.
\end{theorem}

For the motion of the gimbals, for example over a time interval, fix unit vectors $e_i$ perpendicular to $g_i$
and write
\begin{equation}\label{eq:angle}
  h_i=\cos\theta_i\,e_i+\sin\theta_i\,(g_i\times e_i).
\end{equation}

\begin{theorem}\label{thm:motion}
Suppose that no two of the unit vectors $g_1,\dots,g_n$ are parallel. Let the
gimbal angles $\theta_1,\dots,\theta_n$ be continuous real functions on a
connected space, and let $h_i$ be given by~\eqref{eq:angle}. If the total
momentum $\sum_i h_i$ is constant and the setting $(h_1,\dots,h_n)$ is singular
at every point, then $\theta_1,\dots,\theta_n$ are constant.
\end{theorem}

\begin{corollary}[Kurokawa's conjecture]\label{cor:kurokawa}
The conclusion of Theorem~\ref{thm:motion} holds if $n>3$ and any three of the
unit vectors $g_1,\dots,g_n$ are linearly independent.
\end{corollary}

Corollary~\ref{cor:kurokawa} is Conjecture~1 of Kurokawa's survey
\cite[Appendix]{kurokawa}, where arrays with these axes are said to be of
independent type. Yoon \cite[Sections 4.1 and 8.2.3]{yoon} had conjectured the
same, also for wheels of variable speed, for the standard pyramid of four gyros,
with unit axes $(\pm s,0,c)$ and $(0,\pm s,c)$ where $c=1/\sqrt3$. Such a pyramid
is of independent type whenever $s,c\ne0$ and $s^2+c^2=1$, so the corollary
covers it for wheels of equal, nonzero and constant momentum. Wu, Wu and Chou
\cite{wu} proved the conclusion of Theorem~\ref{thm:main} for noncoplanar arrays
mounted symmetrically in a pyramid. Our proof uses no symmetry.

Theorem~\ref{thm:main} fails for parallel axes. Two gyros with the same axis
and opposite momenta have total momentum zero at every angle, and their two
vectors $g_i\times h_i$ are collinear. Thus $H=0$ has infinitely many singular
settings.

\section{Proofs}

A real singular motion is bounded, which hides the obstruction. Over the
complex numbers an infinite family of solutions would have to be unbounded,
and its leading terms are easy to rule out.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Extend the dot and cross products bilinearly to $\C^3$. Let $X\subset\C^{3n}$
be the set of tuples $(h_i)$ with
\[
  g_i\cdot h_i=0,\qquad h_i\cdot h_i=1,\qquad \sum_i h_i=H,\qquad
  \det(g_i\times h_i,\ g_j\times h_j,\ g_k\times h_k)=0
\]
for all $i,j,k$. It contains every singular setting with total momentum $H$,
so it suffices to show that $X$ is finite. A projective variety of positive
dimension meets every hyperplane. Hence, if $X$ were infinite, its projective
closure would have a point at infinity. This point is a nonzero tuple
$(w_i)\in\C^{3n}$ satisfying the leading parts of the equations,
\[
  g_i\cdot w_i=0,\qquad w_i\cdot w_i=0,\qquad \sum_i w_i=0,\qquad
  \det(g_i\times w_i,\ g_j\times w_j,\ g_k\times w_k)=0 .
\]

Let $w_i\ne0$ and write $w_i=x+\sqrt{-1}\,y$ with $x,y$ real. Then $x$ and $y$
are perpendicular to $g_i$, and $w_i\cdot w_i=0$ says that they are orthogonal
and of equal length. They therefore form a basis of the plane $g_i^\perp$, on
which $v\mapsto g_i\times v$ is a quarter turn, so $g_i\times w_i=\pm\sqrt{-1}\,w_i$.
The real and imaginary parts of any nonzero complex multiple of $w_i$ span the same
plane $g_i^\perp$. No two axes are parallel, so these planes are distinct and
no two of the nonzero $w_i$ are proportional.

By the determinant equations the nonzero $w_i$ lie in a two-dimensional
subspace $W\subset\C^3$. The quadratic form $v\cdot v$ is not identically zero
on $W$, since otherwise $W$ would lie in its own orthogonal complement, which
has dimension one. It thus vanishes on at most two lines of $W$. Hence at most
two of the $w_i$ are nonzero, and these are linearly independent, which
contradicts $\sum_i w_i=0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:motion} and Corollary~\ref{cor:kurokawa}]
By Theorem~\ref{thm:main} the continuous map $(h_1,\dots,h_n)$ takes finitely
many values, and it is constant because its domain is connected.
By~\eqref{eq:angle} each $\cos\theta_i$ and $\sin\theta_i$ is constant. Thus
$\theta_i$ takes values in a translate of $2\pi\mathbb Z$ and is constant too.
In the corollary any two axes belong to a linearly independent triple, so no
two are parallel.
\end{proof}

\section{Formal verification}

Both theorems and the corollary are proved in Lean~4 with Mathlib.
Theorem~\ref{thm:main} is
\begin{alltt}
theorem Gyro.finite_singular_settings (g : I \(\to\) V \(\R\)) (H : V \(\R\))
    (unit : \(\forall\) i, g i \(\cdot\) g i = 1)
    (nonparallel : \(\forall\) i j, i \(\ne\) j \(\to\) LinearIndependent \(\R\) ![g i, g j]) :
    \{h : I \(\to\) V \(\R\) | SingularSetting g H h\}.Finite
\end{alltt}
where \texttt{I} is any finite index set, \texttt{V}~$\R$ is $\R^3$ and
\texttt{SingularSetting g H h} consists of the four conditions
$g_i\cdot h_i=0$, $h_i\cdot h_i=1$, $\sum_i h_i=H$ and
$\operatorname{span}\{g_i\times h_i\}\ne\R^3$.
Theorem~\ref{thm:motion} is \texttt{Gyro.angles\_constant}. It assumes that
$\theta=(\theta_1,\dots,\theta_n)$ is continuous on a connected space and that at every point the
momenta~\eqref{eq:angle} form a singular setting with total momentum $H$, and concludes
that $\theta$ takes the same value at any two points.
Corollary~\ref{cor:kurokawa} is \texttt{Gyro.kurokawa\_conjecture}, with more
than three indices and linear independence of $g_i,g_j,g_k$ for distinct
$i,j,k$. The file \texttt{Challenge.lean} restates the three results with
their definitions written out. Lean also checks that $g_i\times h_i$ is the derivative
of~\eqref{eq:angle} in $\theta_i$, that any three of the pyramid axes
$(\pm s,0,c)$ and $(0,\pm s,c)$ are linearly independent when $s,c\ne0$, and that
two gyros with a common axis have infinitely many singular settings with $H=0$.

The Lean proof reaches the solution at infinity by a different route. If there
were infinitely many settings, some coordinate would take distinct values along
a sequence of them. This coordinate is transcendental over $\R$ in the field of
germs of real sequences along a nonprincipal ultrafilter, so that field has a
valuation ring that contains $\R$ but not the coordinate. Dividing by a
coordinate of largest valuation and reducing modulo the maximal ideal gives
$(w_i)$ over the residue field. The rest uses identities for dot and cross
products in place of $g_i\times w_i=\pm\sqrt{-1}\,w_i$. The proofs use only the standard axioms \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}. The code, with instructions
for checking it, is at

\noindent\url{https://github.com/6/clank-lab/tree/kurokawa-gyros-v1/results/kurokawa-gyros}

\end{document}